\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Product-state certification of a noisy-shift marginal},pdfauthor={Mark Gladden},pdfsubject={Finite quantum-channel certification}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\id}{id}

\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\one}{\mathbf 1}
\title{Product-state certification of a noisy-shift marginal}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We give a finite certificate for an arbitrary quantum channel from three input qubits to two output qubits, relative to the target obtained by discarding one input and uniformly dephasing the retained pair. A completely positive, trace-preserving retraction associates each channel with a truth-correct kernel whose off-diagonal blocks are determined by 48 real coefficients. Measured computational transitions and the six coherence blocks define two nonnegative $4\times4$ matrices, $M$ and $R$. For a specified scalar deficit $d$, the full diamond distance is at most $\min\{2,2\norm{M}_2+d+\norm{R}_2\}$. All required data are acquired with 64 single-qubit-product preparations and 72 preparation/readout configurations using only joint $XX$ and $ZZ$ readouts. The proof holds for every finite reference system and imposes no structural promise on the unknown channel beyond complete positivity and trace preservation. A one-block perturbation attains the coherence estimate, while a coherent output rotation shows why populations are also necessary. Direct concentration of the six reconstructed blocks gives a simultaneous finite-confidence bound, with explicit calibration-error terms and sufficient sample costs. For a marginal of a larger system, the certified statement uses one fixed exterior input state. A separate boundary-action estimate states an additional sufficient condition for spectator-uniform control; the result does not establish global transport or resource optimality.
\end{abstract}
\vspace{0.7em}]

\section{Introduction}\label{sec:intro}
A computational truth table can agree perfectly with a desired quantum operation while its action on superpositions is wrong. Combining classical and coherent tests is a familiar response to this problem, particularly for unitary gates~\cite{Hofmann,ZhuZhang,Zeng}. Here the intended operation is mixed and rectangular: it discards one of three input qubits and applies complete computational dephasing with adjustable strength to the remaining pair. We seek a bound on its full diamond distance from an arbitrary physical channel using preparations and readouts that factor into single-qubit operations.

The key step is to separate errors in the computational truth map from coherent errors inside a corrected channel. Summing all output XOR syndromes gives a trace-preserving retraction onto channels with the prescribed classical action. Its positive kernel has six complex $2\times2$ off-diagonal blocks, constrained jointly by positivity. These blocks are reconstructed from product inputs with a single output basis. A second basis measures populations, which control the difference between the actual and corrected channels. The resulting estimate uses the spectral norms of two small, data-dependent comparison matrices.

This construction brings together established ingredients. Schur channels and their coherifications describe the freedom left by fixed classical action~\cite{Coherifying,Dephasing}. Stinespring comparison controls changes of channel implementations~\cite{KSW}, and selected process coefficients can be acquired without reconstructing every channel parameter~\cite{Bendersky,Dumitrescu}. Our contribution is the particular corrected rectangular kernel, its measured spectral bound, and a fixed product schedule for this target. Section~\ref{sec:related} compares the access model and error metric with current certification and tomography results, including the 2026 developments.

The target arises as an adjacent-output marginal of translation with correlated $ZZ$ noise. Index theory for one-dimensional automorphisms~\cite{GNVW,RWW} and information flow for non-unitary cellular automata~\cite{Wagner} motivate transport questions, but a local channel certificate answers a different question. We keep the finite statement separate from any assertion about a global local-dynamics obstruction. In particular, one fixed exterior preparation is part of the observation model, not a route to spectator-independent control.

\section{Target and observation model}\label{sec:model}
Let $U=\C^2$ be the discarded input, $Y=\C^4$ the retained input, and $B=\C^4$ the output. Computational words are $u\in\{0,1\}$ and $y,o\in\{0,1,2,3\}$. Write $\mathrm M_n$ for complex $n\times n$ matrices. For $0\le a\le1$, define
\begin{equation}\label{eq:target}
\begin{aligned}
T_a&=L_a\circ\Tr_U:\mathrm M_8\longrightarrow\mathrm M_4,\\
L_a(\rho)&=a\rho+(1-a)\Delta_Z(\rho),
\end{aligned}
\end{equation}
where $\Delta_Z$ removes every off-diagonal entry of the retained pair. Equivalently,
\begin{equation}\label{eq:matrixunits}
T_a(\ket{u,y}\bra{v,z})
=\delta_{uv}[\delta_{yz}+a(1-\delta_{yz})]\ket y\bra z.
\end{equation}
The principal example is $a=1/4$. Complete pair dephasing differs from parity dephasing and from two independent dephasers with equal single-qubit attenuation. The map is trace preserving, with $T_a(I_8)=2I_4$; its adjoint, rather than its state-picture map, is unital.

The comparator $G:\mathrm M_8\to\mathrm M_4$ is arbitrary CPTP. No unitary, Pauli, covariance, unitality, Markovianity or Kraus-rank assumption is imposed. If $G$ comes from a larger channel $\Lambda$, it has the form
\begin{equation}\label{eq:compression}
G(\rho)=\Tr_{B^c}\Lambda(\rho\otimes\tau),
\end{equation}
with one specified exterior state $\tau$ independent of $\rho$. The same $\tau$ is used in every preparation. An initially correlated input--environment assignment need not define a CPTP map on arbitrary inputs and is not covered by this model.

For a difference of maps define
\begin{equation}\label{eq:error}
\E(G,H)=\sup_{r\ge1,\ O\ne0}
\frac{\norm{[(G^\dagger-H^\dagger)\otimes\id_r](O)}_\infty}
{\norm O_\infty}.
\end{equation}
The supremum permits arbitrary complex observables $O$ on $B\otimes\C^r$. Finite-dimensional norm duality identifies it with the full, unhalved diamond norm $\norm{G-H}_\diamond$~\cite{Watrous}. It is at most two for channels. We prove the complete-observable estimate directly; no restriction to measured Pauli observables enters this norm.

Use the normalized, input-first Choi convention
\begin{equation}\label{eq:choi}
J_G=\frac18\sum_{i,j=0}^7\ket i\bra j\otimes G(\ket i\bra j).
\end{equation}
For ordinary matrices, $\norm\cdot_2$ means spectral norm and $\norm\cdot_{\rm F}$ means Frobenius norm. Input ordering is $(u,y)$, but a kernel block $C_{yz}$ is the $2\times2$ matrix with entries indexed by $u,v$.

\section{The measured certificate}\label{sec:certificate}
Let $K_\alpha$ be any Kraus family of $G$. The computational preparations and joint $ZZ$ readout determine
\begin{equation}\label{eq:pop}
p(o\mid u,y)=\sum_\alpha|K_\alpha(o,(u,y))|^2.
\end{equation}
Define
\begin{equation}\label{eq:M}
\begin{aligned}
M_{oy}&=\begin{cases}
\sqrt{p(o\mid0,y)+p(o\mid1,y)},&o\ne y,\\
0,&o=y,
\end{cases}\\
d&=\min\left\{1,\max_y\sum_o M_{oy}^2\right\}.
\end{aligned}
\end{equation}
The average computational failure is $q=\norm M_{\rm F}^2/8$.

To define the coherence data, let $W$ be the fixed basis permutation
\begin{equation}\label{eq:decode}
\begin{aligned}
W\ket{u,y,o}&=\ket{u,y,o\oplus y},\\
A_G&=\Tr_s(WJ_GW^\dagger),\qquad C=8A_G.
\end{aligned}
\end{equation}
Here $\oplus$ is bitwise XOR, and $s=o\oplus y$ is a two-bit syndrome. The next section proves $C\succeq0$ and $C_{yy}=I_2$. Set
\begin{equation}\label{eq:R}
R_{yz}=\begin{cases}\norm{C_{yz}-aI_2}_2,&y\ne z,\\0,&y=z.\end{cases}
\end{equation}
Thus $M$ and $R$ are nonnegative $4\times4$ matrices, with $R$ symmetric.

\begin{theorem}[Finite product-data certificate]\label{thm:main}
For every CPTP $G:\mathrm M_8\to\mathrm M_4$ and every $a\in[0,1]$,
\begin{equation}\label{eq:main}
\norm{G-T_a}_\diamond
\le\min\{2,\ 2\norm M_2+d+\norm R_2\}.
\end{equation}
The quantities in this bound are determined by 64 distinct single-qubit-product inputs in 72 preparation/readout configurations: all products of $\{\ket0,\ket1,\ket{+X},\ket{+Y}\}$ with joint $XX$ readout, and the eight computational inputs with joint $ZZ$ readout.
\end{theorem}
A configuration specifies a preparation and a readout, not a single channel use. Repeated uses are needed to estimate its outcome probabilities. The schedule reconstructs the corrected kernel $C$, not the full arbitrary channel $G$. Complete positivity and measured leakage control the part that is not reconstructed. The statement concerns the fixed compression~\eqref{eq:compression} whenever an exterior exists.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{acquisition.pdf}
\caption{Data used by the certificate. Each $XX$ outcome pair yields $XI$, $IX$ and $XX$ statistics; each $ZZ$ outcome yields a computational transition. The decoded kernel is computed from these data without physically implementing the memory-assisted retraction. Counts denote configurations, not shots.}\label{fig:acquisition}
\end{figure}

\section{Proof of the certificate}\label{sec:proof}
\subsection{A trace-preserving syndrome retraction}
Define corrected Kraus operators by
\begin{equation}\label{eq:correctedkraus}
\bar K_{\alpha,s}(o,(u,y))
=\one_{o=y}K_\alpha(y\oplus s,(u,y)),
\end{equation}
and let $\bar G$ be their CP map. Summing all syndromes is essential. The correct-output mask alone need not preserve trace.

\begin{lemma}[Corrected kernel]\label{lem:retraction}
The map $\bar G$ is CPTP and is independent of the Kraus representation. Its kernel is $C$ from~\eqref{eq:decode}, with
\begin{equation}\label{eq:Cscalar}
C_{yz}[u,v]=\sum_{\alpha,s}K_\alpha(y\oplus s,(u,y))
\overline{K_\alpha(z\oplus s,(v,z))},
\end{equation}
and
\begin{equation}\label{eq:kernelaction}
\bar G(\ket{u,y}\bra{v,z})=C_{yz}[u,v]\ket y\bra z.
\end{equation}
Moreover $C\succeq0$, $C_{yy}=I_2$, and $G\mapsto\bar G$ is a retraction onto the channels satisfying $G(\ket{u,y}\bra{u,y})=\ket y\bra y$ for every $u,y$.
\end{lemma}
\begin{proof}
The completeness matrix has entries
\begin{align*}
&\sum_{\alpha,s}(\bar K_{\alpha,s}^\dagger\bar K_{\alpha,s})_{(u,y),(v,z)}\\
&\quad=\delta_{yz}\sum_{\alpha,o}\overline{K_\alpha(o,(u,y))}K_\alpha(o,(v,y))\\
&\quad=\delta_{yz}\delta_{uv}.
\end{align*}
This proves trace preservation. Computing~\eqref{eq:decode} entrywise gives~\eqref{eq:Cscalar}; consequently the kernel depends only on $J_G$ and is positive. Completeness within each fixed $y$ gives $C_{yy}=I_2$ (with the equivalent conjugate ordering in~\eqref{eq:Cscalar}). Formula~\eqref{eq:kernelaction} follows directly.

If the computational truth map is exact, every wrong-output probability is zero. As a sum of nonnegative squared amplitudes, it forces each corresponding Kraus entry to vanish. Only $s=0$ remains in~\eqref{eq:correctedkraus}, so $\bar G=G$. Every corrected channel has this truth map, which also proves idempotence.
\end{proof}
Conversely, any positive kernel with $C_{yy}=I_2$ defines a CPTP channel through~\eqref{eq:kernelaction}: factor $C=\sum_j v_jv_j^\dagger$ and use Kraus entries $K_j(o,(u,y))=\one_{o=y}v_j(u,y)$. The same completeness computation applies.

The target has kernel $C^a=I_2\otimes[(1-a)I_4+a\one\one^{\mathrm T}]$ in $(u,y)$ ordering. Its eigenvalues are $1+3a$ and $1-a$, each with the corresponding discarded-bit multiplicity. This explicitly verifies positivity at both endpoints and strict positivity for $a<1$.

The retraction also has a conventional memory-assisted implementation. This clarifies its resource status; it is not an operation used by the acquisition protocol.
\begin{proposition}[Memory realization]\label{prop:superchannel}
Let $M_0=\C^4$ be a memory, and define an isometry and a unitary permutation by
\begin{equation}\label{eq:SQ}
\begin{aligned}
S\ket{u,y}&=\ket{u,y}\otimes\ket y_{M_0},\\
Q(\ket o_B\otimes\ket y_{M_0})&=\ket y_{Y_{\rm out}}\otimes\ket{o\oplus y}_s.
\end{aligned}
\end{equation}
Then, for every $G$,
\begin{equation}\label{eq:superchannel}
\bar G(\rho)=\Tr_s Q(G\otimes\id_{M_0})(S\rho S^\dagger)Q^\dagger.
\end{equation}
\end{proposition}
\begin{proof}
The Kraus arm after tracing $s$ is
$L_{\alpha,s}=(I\otimes\bra s)Q(K_\alpha\otimes I)S$.
On $\ket{u,y}$ it equals
$K_\alpha(y\oplus s,(u,y))\ket y$, exactly~\eqref{eq:correctedkraus}. Equality on the basis proves equality of the maps, also under reference amplification.
\end{proof}
The preprocessing coherently copies a distinguished basis label; it does not clone an arbitrary state. Two initialized memory qubits, controlled operations before and after $G$, and a bypass quantum wire realize a deterministic superchannel of the standard form~\cite[Theorem 1]{Supermaps}. These resources alter the experiment and are not assumed free in a local-dynamics problem. The map replaces generic computational transitions by the desired truth map, unlike the transition-preserving dephasing superchannels of Ref.~\cite[Definition 3]{Dephasing}. Building the retraction verifies no property of the original channel by itself; the original product experiment uses none of these additional coherent resources.

\subsection{Scalar comparison of block operators}
We record the elementary estimate used twice below. Suppose an operator $H$ has blocks $H_{ij}$ and $h$ is a nonnegative scalar matrix with $\norm{H_{ij}}_2\le h_{ij}$. For a vector $x=(x_j)$ put $z_j=\norm{x_j}$. Then
\begin{equation}\label{eq:block}
\norm{(Hx)_i}\le\sum_j h_{ij}z_j,
\qquad \norm{Hx}\le\norm h_2\norm x.
\end{equation}
Hence $\norm H_2\le\norm h_2$. This statement applies to rectangular blocks. It also applies after tensoring each actual block with an identity, because the block operator norm is unchanged. One must not replace that norm by the Frobenius norm of the amplified block, which would introduce a reference-dimension factor.

\subsection{Transition geometry controls leakage}
Stack the Kraus operators into a Stinespring isometry $V$. Let $V_c$ keep only the amplitudes with output $o=y$, and let $G_c$ be the associated CP map. Different $y$-blocks of $V_c$ have orthogonal output support. In a fixed block its Gram matrix $H_y$ is a positive sub-sum of the full Kraus completeness block $I_2$. Thus $V_c^\dagger V_c\le I_8$ and $\norm{V_c}_2\le1$. This uses completeness, not an assertion that arbitrary entrywise masking is contractive.

Put $B_0=V-V_c$. Its $(o,y)$ block is an environment-by-two matrix with Frobenius norm $M_{oy}$. By~\eqref{eq:block},
\begin{equation}\label{eq:bad}
\norm{B_0}_2\le\norm M_2.
\end{equation}
For every reference-assisted complex observable, the sandwich difference expands as
\begin{align*}
V^\dagger O V-V_c^\dagger O V_c
&=(V-V_c)^\dagger O V\\
&\quad+V_c^\dagger O(V-V_c),
\end{align*}
with reference and environment identities understood. Both $V$ and $V_c$ are contractions, so
\begin{equation}\label{eq:maskbound}
\E(G,G_c)\le2\norm M_2.
\end{equation}
This is the elementary common-dilation direction of Stinespring continuity~\cite{KSW}; here the masked map is not itself trace preserving.

The remainder $\bar G-G_c$ is CP, given by the nonzero-syndrome arms. Stacking those arms into $L$ gives, for every amplified observable,
$\norm{L^\dagger(O\otimes I)L}\le\norm{L^\dagger L}_2\norm O$.
Its completeness matrix has blocks
\begin{equation}\label{eq:deficit}
D_y=I_2-H_y,\qquad 0\preceq D_y\preceq I_2,
\qquad\Tr D_y=\sum_oM_{oy}^2.
\end{equation}
Consequently $\norm{D_y}_2\le\min\{1,\Tr D_y\}$ and
\begin{equation}\label{eq:leak}
\E(G,\bar G)\le2\norm M_2+d.
\end{equation}
The residual $d$ cannot be dropped by treating the good mask as a channel. Since $\norm M_2\le\norm M_{\rm F}=\sqrt{8q}$, measured transition geometry can improve on a bound that retains only average truth failure.

\subsection{Reference-uniform coherence control}
For $O$ on $B\otimes\C^r$, let $O_{yz}$ be its reference-valued output block. Equations~\eqref{eq:matrixunits} and~\eqref{eq:kernelaction} give, after grouping the input by $y$, the $(y,z)$ block of the amplified adjoint difference as
\begin{equation}\label{eq:cohblock}
\overline{C_{yz}-aI_2}\otimes O_{yz}\quad (y\ne z),
\end{equation}
with zero diagonal blocks. Each compression satisfies $\norm{O_{yz}}_2\le\norm O_2$. The comparison matrix in~\eqref{eq:block} is therefore $R\norm O_2$, proving
\begin{equation}\label{eq:coh}
\E(\bar G,T_a)\le\norm R_2.
\end{equation}
No sum over $r$ is present. Combining~\eqref{eq:leak}, \eqref{eq:coh}, the triangle inequality and the channel-distance cap proves~\eqref{eq:main}. Section~\ref{sec:acquisition} establishes its acquisition assertion.

\section{Exact product acquisition}\label{sec:acquisition}
Let $\sigma_0=I$, $\sigma_1=X$, $\sigma_2=Y$, $\sigma_3=Z$. Retained-pair words $\nu=(\nu_1,\nu_2)$ range over the 12 choices containing at least one $X$ or $Y$, while $\mu$ ranges over the four Paulis on $U$. Define the 48 real moments
\begin{equation}\label{eq:moments}
\ell_{\mu\nu}=\Tr[(\sigma_\mu\otimes\sigma_{\nu_1}\otimes\sigma_{\nu_2})A_G].
\end{equation}
The other 16 Pauli coefficients are fixed by $C_{yy}=I_2$: the total identity coefficient is one, all others zero. Orthogonality of the Pauli basis yields
\begin{equation}\label{eq:reconstruct}
C=I_8+\sum_{\mu,\nu}\ell_{\mu\nu}\,
\sigma_\mu\otimes\sigma_{\nu_1}\otimes\sigma_{\nu_2}.
\end{equation}
For the target, the only nonzero moments in this sum are $\ell_{I,XI}=\ell_{I,IX}=\ell_{I,XX}=a$.

Put $t_j=1$ if $\nu_j\in\{X,Y\}$ and zero otherwise. If $P_{\mu\nu}$ denotes the three-qubit Pauli word and $X^t=X^{t_1}\otimes X^{t_2}$, direct conjugation gives
\begin{equation}\label{eq:lift}
W^\dagger(P_{\mu\nu}\otimes I_4)W=P_{\mu\nu}\otimes X^t.
\end{equation}
The Choi trace identity then gives
\begin{equation}\label{eq:acquire}
\ell_{\mu\nu}=\frac18\Tr[X^tG(P_{\mu\nu}^{\mathrm T})].
\end{equation}
The factor $1/8$ and the input transpose follow from~\eqref{eq:choi}; every input $Y$ changes sign.

For $\rho_s=\ket s\bra s$ the required one-qubit expansions are
\begin{equation}\label{eq:frame}
\begin{aligned}
I&=\rho_0+\rho_1,& Z&=\rho_0-\rho_1,\\
X&=2\rho_{+X}-\rho_0-\rho_1,&
Y^{\mathrm T}&=\rho_0+\rho_1-2\rho_{+Y}.
\end{aligned}
\end{equation}
Their tensor products express~\eqref{eq:acquire} in 64 physical product preparations. Joint $XX$ readout supplies all three nonidentity $X^t$ expectations from the same outcomes. The largest absolute sum of a reconstruction row is $4^3/8=8$. Adding eight computational preparations with joint $ZZ$ readout yields the schedule in Theorem~\ref{thm:main}. The computational inputs are reused in both bases, explaining why 64 distinct states give 72 configurations.

Selective process measurements~\cite{Bendersky,Dumitrescu} and product/local gate verification~\cite{ZhuZhang,Zeng} precede this schedule. The earlier finite development identified in Appendix~\ref{app:artifacts} already identified a 48-parameter truth-supported kernel and a 576-configuration product-tomography fallback. The present 48 coefficients refer instead to the all-syndrome decoded kernel. They differ from correct-output masked moments at nonzero leakage. The reduction from that explicit fallback does not establish a minimal configuration count. Omitting $\ket{+Y}$ from this menu leaves only real discarded-bit probes and loses identifiability (Appendix~\ref{app:phase}). Other calibrated non-real states could replace it in a different spanning frame.

\section{Sharpness and physical limits}\label{sec:limits}
\subsection{An attained coherence estimate}
Suppose $C=C^a$ except for one pair of off-diagonal blocks, changed by $E$ and $E^\dagger$, and suppose $C\succeq0$. It defines a truth-correct channel by~\eqref{eq:kernelaction}, so $M=0$. Matrix $R$ has a single weighted edge and $\norm R_2=\norm E_2$. The norm-one output flip $\ket y\bra z+\ket z\bra y$ produces an input operator with blocks $\overline E$ and its adjoint, attaining norm $\norm E_2$. Thus
\begin{equation}\label{eq:sharp}
\norm{G-T_a}_\diamond=\norm E_2.
\end{equation}
An explicit sufficient physical range is $\norm E_2\le1-a$. Indeed, $\lambda_{\min}(C^a)=1-a$, and the Hermitian edge perturbation has only the nonzero block $\left(\begin{smallmatrix}0&E\\E^\dagger&0\end{smallmatrix}\right)$, of norm $\norm E_2$. Hence the perturbed minimum eigenvalue is at least $1-a-\norm E_2$. The closed inequality guarantees positive semidefiniteness; at $a=1$ it allows only $E=0$. This is a sufficient radius and an attained coherence bound, not a necessary radius or global optimality of~\eqref{eq:main}.

\subsection{Why populations cannot be omitted}
Postcompose the target with $U_\theta=e^{-i\theta(X\otimes I)}$ and call the channel $G_\theta$. Its corrected kernel remains $C^a$: the syndrome vectors for $U_\theta$ are the same for every retained word, with amplitudes $\cos\theta$ and $-i\sin\theta$. Therefore $R=0$ and all 48 moments equal their target values. Nevertheless
\begin{equation}\label{eq:rotation}
q=\sin^2\theta,\qquad
\norm{G_\theta-T_a}_\diamond=2|\sin\theta|.
\end{equation}
The equality holds for every real $\theta$ and every $a\in[0,1]$. To see the upper bound, put $H=X\otimes I$. For any pure output--reference state $\psi$, the number $h=\langle\psi|(H\otimes I)|\psi\rangle$ is real, so
\[
|\langle\psi|(U_\theta\otimes I)|\psi\rangle|^2
=\cos^2\theta+\sin^2\theta\,h^2\ge\cos^2\theta.
\]
The pure-state trace distance is at most $2|\sin\theta|$; convexity gives the same bound for mixed states. Apply the state-input characterization of a channel difference's diamond norm~\cite[Sec.~4]{Watrous} to $(T_a\otimes\id)(\rho)$. Conversely, a computational input produces a pure computational output and attains this distance. Thus the measured failure $q$ must control a square-root error even when every decoded moment is exact. In this family $M=\sqrt2|\sin\theta|P$, with $P$ the first-bit-flip permutation, and $d=\min\{1,2\sin^2\theta\}$. The certificate has the required square-root order but is not tight here (Fig.~\ref{fig:bounds}).

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{bounds.pdf}
\caption{Analytic test families at $a=1/4$, reproduced from explicit physical Kraus operators. Top: coherent output rotation has $R=0$ and exact diamond distance $2\sqrt q$; the certificate retains the population term. Bottom: perturb the edge $(y,z)=(0,3)$ by $E=tB/\norm B_2$, where $B=\left(\begin{smallmatrix}0.2+0.1i&1\\-0.3i&0.1\end{smallmatrix}\right)$ and $0\le t\le0.6<1-a$. The coherence certificate and an observable witness coincide. Curves are exact formulas, with computed checks; they are not experimental data or numerical diamond-norm optimizations.}\label{fig:bounds}
\end{figure}

\subsection{Complete positivity and the exterior}
Complete positivity cannot be replaced by positivity and trace preservation. Let $\Theta_B$ denote computational-basis output transposition and set
\begin{equation}\label{eq:fake}
F_a=\Theta_B\circ T_a.
\end{equation}
This map is positive and trace preserving, so ordinary states still yield ordinary states. Every joint $XX$ or $ZZ$ outcome effect $E$ is real symmetric. Thus, for every preparation $\rho$,
\[
\Tr[E F_a(\rho)]=\Tr[E^{\mathrm T}T_a(\rho)]
=\Tr[E T_a(\rho)].
\]
In particular, all 72 full outcome distributions agree exactly with the target. Nevertheless, for $a>0$, its normalized Choi matrix on the subspace spanned by $\ket{u,y,z},\ket{u,z,y}$, with $y\ne z$, is
\[
\begin{pmatrix}0&a/8\\a/8&0\end{pmatrix}.
\]
The antisymmetric vector has eigenvalue $-a/8$, proving that $F_a$ is not CP. On the product input $\ket0_U\otimes\ket{+Y}\otimes\ket0$, transposition reverses the imaginary coherence, giving output trace distance $2a$ from the target. At $a=1/4$ this is $1/2$ despite identical measured data. At $a=0$ the two maps coincide. This is an analytic non-CP example, not a physical-channel counterexample. An inverse-noise-peeled map likewise requires a separate CP justification before the certificate can apply.

Even complete data for one compression cannot remove the fixed-exterior condition. Appendix~\ref{app:exterior} constructs two physical channels $G_+$ and $G_-$ with $(G_++G_-)/2=T_{1/4}$ but a product-input trace error $1/2$ for each branch. An exterior classical bit can select the branch. A maximally mixed bit produces the exact target channel; a fixed bit produces the error. This is an identifiability obstruction for the observation model, not a local-Lindblad realization claim.

\section{Finite-sample interpretation}\label{sec:sampling}
The same product data admit a substantially sharper confidence analysis than bounding 48 moments separately. For each off-diagonal block, only one of the parities $XI$, $IX$ or $XX$ is needed from any joint shot. Directly concentrating its matrix-valued reconstruction preserves this structure. Let $h(y,z)$ be the Hamming distance of the retained two-bit words. With $n$ independent repetitions per configuration and total failure probability $\alpha$, the simultaneous block radii are
\begin{equation}\label{eq:directradius}
r_h=\sqrt{\frac{2\,3^h(4+\sqrt2)\log(48/\alpha)}{n}},
\qquad h\in\{1,2\}.
\end{equation}
These radii use scalar Hoeffding bounds inside a matrix Laplace-transform argument~\cite{Hoeffding,Tropp}. They are not obtained by substituting a better constant into a generic matrix Hoeffding theorem. Appendix~\ref{app:statistics} gives the exact reconstruction, proof, population bounds and calibration extension.

Under ideal calibration, replace $R_{yz}$ in Theorem~\ref{thm:main} by $\norm{\widehat C_{yz}-aI_2}_2+r_{h(y,z)}$ and use simultaneous one-sided population limits. The result covers the same fixed channel with probability at least $1-\alpha$. Independence is required across shots and configurations. The three parities within a joint shot, and the six estimated blocks, need not be independent. Independence between channel uses does not assert Markovian dynamics within one use.

\begin{table}[tb]
\centering\small
\caption{Ideal-mean 95\% upper-bound illustrations at $a=1/4$, using equal shots per configuration and zero observed wrong outputs. These are sufficient-cost comparisons, not experimental data, coverage simulations or sample lower bounds.}\label{tab:cost}
\begin{tabular}{@{}rrr@{}}\toprule
Total uses & Momentwise & Direct blocks\\\midrule
$720{,}000$ & $2$ & $0.788623$\\
$72{,}000{,}000$ & $0.865771$ & $0.078480$\\
$7{,}200{,}000{,}000$ & $0.086573$ & $0.007844$\\\bottomrule
\end{tabular}
\end{table}
For an ideal displayed bound below $0.1$, a simple equal-allocation prescription uses $44{,}424{,}000$ channel uses, versus approximately $5.396$ billion under the earlier formula. A pre-specified unequal allocation reduces the sufficient total to $40{,}075{,}200$ uses (Appendix~\ref{app:statistics}). These fixed shot totals make the formula fall below $0.1$ when the reconstructed coherences equal their ideal target means and the observed wrong-output counts are zero. In an actual run the confidence bound is evaluated at the realized block estimates and counts, so its value is random. The $95\%$ guarantee concerns coverage of that computed bound; the ideal-data calculation neither supplies a probability of reporting a bound below $0.1$ nor prescribes a stopping rule. The comparison in Table~\ref{tab:cost} retains the same population confidence limits and shot allocation. The improvement therefore comes from the coherence analysis. It does not prove statistical optimality or laboratory practicality. Known preparation and readout errors contribute a nonvanishing systematic term; merely increasing $n$ cannot remove it.

\section{Related work}\label{sec:related}
The distinction between settings, uses and access resources matters when comparing to the literature. Hofmann's complementary classical fidelities bound process fidelity relative to a unitary~\cite{Hofmann}; product gate verification~\cite{ZhuZhang,Zeng} also uses unitary targets and fidelity-based objectives. Bendersky--Pastawski--Paz estimate selected process coefficients using state designs and, for their displayed off-diagonal scheme, a clean ancilla~\cite{Bendersky}. Our target is mixed and rectangular, the preparation frame is a fixed tensor product, and the guarantee is full diamond distance.

Low-rank process recovery from pure inputs and expectation measurements can use substantially fewer settings than general tomography~\cite{Kliesch}. Its theorem assumes low Kraus rank and generic design measurements, which do not follow from using four states on each qubit. Here the unknown channel may have arbitrary Kraus rank; its full Choi matrix is not reconstructed.

Incoherent channel certification forbids quantum memory across uses, not entanglement within a prepared register. Fawzi et al.~\cite{Fawzi} give unitary-target and depolarizing-target tests with distinct trace- and diamond-distance complexities. The 2026 unitary result of Chen--Wang--Zhang~\cite{Hierarchy} attains $\Theta(d/\varepsilon^2)$ incoherent sample complexity with ancilla-assisted probes, improving the earlier diamond-distance comparison. Its upper protocol uses maximally entangled system--ancilla inputs. The target class and resources differ from Theorem~\ref{thm:main}, so these rates do not compare the protocols on a common task.

Full-channel reconstruction has another objective. Oufkir~\cite{Oufkir} studies nonadaptive incoherent diamond tomography. Mele--Bittel~\cite{OptimalLearning} give $O(d_{\rm in}d_{\rm out}k/\varepsilon^2)$ uses for rank-at-most-$k$ rectangular channels at fixed success probability, using Choi preparation and collective processing. Chen et al.~\cite{Tomography2026} obtain optimal rates and a dilation-dependent phase transition with coherent/adaptive query access. These 2026 results avoid naive Choi trace-norm conversion losses in general learning settings. Our direct block estimate is a target-specific alternative, not a first general route to diamond control without such a loss. Matrix concentration and finite-confidence process tomography also predate this construction. Projected least-squares process tomography gives nonasymptotic Choi-matrix error bounds~\cite{PLSTomography}, and general process confidence regions can bound diamond distance~\cite{ProcessErrorBars}. Our statistical addition is the explicit six-block product-frame factorization and its constants for this certificate, using established concentration machinery.

Local randomized product tomography can reconstruct global channels under conditional-mutual-information decay assumptions~\cite{LiuWild}. Its general error guarantee is normalized Choi trace distance, with stronger conversion for Pauli channels. Learning selected expectations from product stabilizer inputs in noisy random circuits also uses explicit noise and circuit assumptions~\cite{NoisyLearning}. Neither hypothesis is available for arbitrary $G$ here, and neither supplies spectator removal for~\eqref{eq:compression}.

\section{Verification and reproducibility}\label{sec:verification}
The versioned companion supplement C129-R09~\cite{C129Artifacts}, retained in the private research archive, identifies the source, code and formal evidence summarized in Appendix~\ref{app:artifacts}. Finite controls test the decoder, kernel reconstruction, Kraus completeness, block estimates and physical examples. Source-suite sizes, additional audits, numerical residuals and exact source hashes are recorded there. These probes supplement the analytic proofs; they do not establish universal suprema.

The current code constructs the memory circuit, compares its Kraus arms with~\eqref{eq:correctedkraus}, and regenerates the figures from saved formulas and data. The confidence interface validates raw integer joint counts before reconstructing correlated $XX$ summaries. Floating-point beta quantiles are not outward-rounded interval certificates. The revised confidence interface accepts independently justified calibration envelopes; it neither estimates them from the certification counts nor covers unmodeled drift.

Two formal developments have distinct scopes. The earlier sixteen-module development covers the rectangular target, ring restriction, masked-moment robustness and an acquisition scheme allowing entanglement within the retained pair. A later fifteen-module compilation verifies the all-syndrome corrected Kraus family, positive decoded kernel, retraction, and coherent-memory identity for arbitrary finite reference systems. It also verifies the physical product frame, XOR Pauli lift, normalized joint $XX$ Born acquisition, the 48 measured and sixteen fixed coefficients, 64 distinct inputs, the 72-configuration count and frame-row bound eight. The fifteen modules comprise fourteen extension/support modules and one documented compatibility port of the finite-Kraus base. Saved compilation and ordinary axiom audits bind these exact sources.

The present extension adds two compact modules tied to the same transposed product frame. They prove the direct coefficient factorization, both Gram sums in~\eqref{eq:blockvariance}, the four distance-one and two distance-two edge counts, and genuine Euclidean operator-norm upper bounds for the variance and uniform calibration term~\eqref{eq:uniformspam}. All fifteen preceding modules were replayed unchanged. These deterministic results do not formalize the matrix Laplace-transform probability argument or its complete end-to-end acquisition join.

\textbf{Formal scope remains partial.} The main spectral/diamond certificate, general inverse Pauli reconstruction, separate $ZZ$ Born identification, matrix concentration theorem and the two norm clarifications in Section~\ref{sec:limits} and the boundary-action interface remain analytic. The positive-transposition example is also analytic. The decoded moments are not the earlier masked quantities. The supplement gives exact theorem names, assumptions, omitted claims and the provenance of the additions; it does not claim a formal proof of Theorem~\ref{thm:main}.

AI systems contributed substantially to mathematical development, coding, literature comparison, drafting and internal critical review. These contributions and internal checks are not external human peer review and do not imply formal verification of every analytic claim. The accompanying provenance and claim maps distinguish derivations, numerical checks and accepted formal results.

\section{Conclusion}
A fixed product menu can bound the full diamond distance of an arbitrary $8\to4$ physical channel from a mixed noisy-shift marginal. Its two components measure complementary information: computational transitions control leakage, while a decoded positive kernel controls coherences. The resulting spectral estimate is uniform over reference systems and has an attained coherence case. Direct block concentration reduces the demonstrated sufficient statistical cost, and explicit calibration envelopes separate systematic from sampling error. Practical calibration costs and an optimal configuration count remain open. Appendix~\ref{app:boundary} gives a conditional spectator-uniform estimate from a separately bounded boundary action. The unrestricted local-dynamics transport problem remains open here.

\appendix
\section{Origin of the pair-dephasing target}\label{app:ring}
For a ring of $N\ge4$ qubits, consider commuting nearest-neighbor $ZZ$ noise whose adjoint bond factor acts as one on commuting Pauli words and as $r^{-1}$ on anticommuting words, with $r\ge1$. Such factors belong to the established correlated Pauli-Lindblad framework~\cite{PauliLindblad}. Let $t_j=1$ when the local Pauli at site $j$ is $X$ or $Y$, and zero for $I$ or $Z$. Bond $j,j+1$ anticommutes exactly when $t_j\ne t_{j+1}$, so the total multiplier is
\begin{equation}\label{eq:walls}
r^{-\sum_j\one_{t_j\ne t_{j+1}}}.
\end{equation}
An observable supported on two adjacent sites has either no transverse factors or exactly two domain walls. This remains true when both sites are transverse and for a wrapping pair; the crossing bonds must be retained. Thus every off-diagonal pair Pauli is multiplied by $a=r^{-2}$, while diagonal pair Paulis are unchanged. Translation relabels the two source sites, and the third input is discarded. The resulting marginal is~\eqref{eq:target}, with $a=1/4$ at $r=2$. The endpoint $a=0$ is also a well-defined channel, although it is only a limiting value of this finite-$r$ parameterization.

This calculation identifies the target's exact marginal. It does not constrain an arbitrary comparator's exterior dependence, prove a local realization of translation composed with noise, or transfer a finite marginal error to a global norm. Global automorphism results~\cite{GNVW,RWW} and noisy information-flow diagnostics~\cite{Wagner} retain their own hypotheses.

\section{Direct simultaneous confidence}\label{app:statistics}
Assume a fixed CPTP channel, known $a$, and independent repetitions of calibrated preparations and joint readouts. All sample sizes and error allocations below are fixed before observing the certification data. The equal-shot design uses $n$ repetitions in every configuration. The extension to $n_X$ repetitions in each $XX$ configuration and $n_Z$ in each $ZZ$ configuration costs $64n_X+8n_Z$ uses.

\subsection{Population confidence}
Choose $\alpha_X,\alpha_Z>0$ with $\alpha_X+\alpha_Z=\alpha$. For every one of the 32 computational transition probabilities, the upper Clopper--Pearson limit~\cite{ClopperPearson} is
\begin{equation}\label{eq:cp}
p^+(k)=\begin{cases}
1,&k=n_Z,\\
\operatorname{Beta}^{-1}(1-\alpha_Z/32;k+1,n_Z-k),&k<n_Z.
\end{cases}
\end{equation}
Replacing $p$ by $p^+$ in~\eqref{eq:M} defines $M^+,d^+$. Binomial coverage and a union bound give simultaneous population domination with failure at most $\alpha_Z$. No independence among the four outcomes of a multinomial measurement is assumed. Only 24 wrong-output entries enter $M$; retaining the allocation to all 32 makes comparison with the earlier prescription direct.

\subsection{The direct block frame}
Label the single-qubit preparations $s=0,1,2,3$ as $0,1,+X,+Y$, respectively, and define Hermitian matrices
\begin{equation}\label{eq:Dframe}
\begin{aligned}
D_0&=(I-X+Y+Z)/2,\\
D_1&=(I-X+Y-Z)/2,\quad D_2=X,\quad D_3=-Y.
\end{aligned}
\end{equation}
For single retained bits $b,c$, define the four-component vectors
\begin{equation}\label{eq:fframe}
\begin{aligned}
f_{00}&=(1,0,0,0),& f_{11}&=(0,1,0,0),\\
f_{01}&=\bigl(-(1+i)/2,-(1+i)/2,1,i\bigr),\\
f_{10}&=\overline{f_{01}}.
\end{aligned}
\end{equation}
The signs in~\eqref{eq:Dframe}--\eqref{eq:fframe} include the input transpose in~\eqref{eq:acquire}. For $y\ne z$ and $s=(s_u,s_1,s_2)$ put
\begin{equation}\label{eq:Aframe}
A_{yz,s}=D_{s_u} f_{y_1z_1}(s_1) f_{y_2z_2}(s_2).
\end{equation}
A joint $XX$ shot returns $(x_1,x_2)\in\{\pm1\}^2$. With $t=y\oplus z$, use only $\xi_{s,t}=x_1^{t_1}x_2^{t_2}$. Combining~\eqref{eq:reconstruct} and the physical frame~\eqref{eq:frame} gives
\begin{equation}\label{eq:directest}
C_{yz}=\sum_s A_{yz,s}\,\mathbb E\xi_{s,t},
\qquad\widehat C_{yz}=\sum_s A_{yz,s}\,\overline\xi_{s,t}.
\end{equation}
Here $C$ is the unnormalized kernel $8A_G$, not the normalized decoded Choi state. Indeed each $D$ and $f$ is one half of the corresponding transposed-Pauli frame contraction, so their product reproduces the factor $1/8$ in~\eqref{eq:acquire}. For off-diagonal $y,z$, every nonzero Pauli entry has precisely the transverse pattern $t$.

Direct $2\times2$ multiplication yields
\begin{align}
\sum_{s_u}D_{s_u}^2&=4I-X+Y,\label{eq:Dvariance}\\
\sum_v|f_{bc}(v)|^2&=\begin{cases}1,&b=c,\\3,&b\ne c.\end{cases}\nonumber
\end{align}
Consequently, for $h=h(y,z)$,
\begin{equation}\label{eq:blockvariance}
\sum_s A_{yz,s}A_{yz,s}^\dagger
=\sum_s A_{yz,s}^\dagger A_{yz,s}
=3^h(4I-X+Y).
\end{equation}
The largest eigenvalue of $4I-X+Y$ is $4+\sqrt2$.

\begin{theorem}[Six-block confidence]\label{thm:blocks}
Under the stated ideal-calibration assumptions, with probability at least $1-\alpha_X$, all six off-diagonal blocks satisfy
\begin{equation}\label{eq:blockconfidence}
\begin{aligned}
\norm{\widehat C_{yz}-C_{yz}}_2&\le r_{h(y,z)},\\
r_h&=\sqrt{\frac{2\,3^h(4+\sqrt2)\log(24/\alpha_X)}{n_X}}.
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
For a fixed block let $H_s=\left(\begin{smallmatrix}0&A_{yz,s}\\A_{yz,s}^\dagger&0\end{smallmatrix}\right)$, a $4\times4$ Hermitian dilation. One centered shot contributes $(\xi-\mathbb E\xi)H_s/n_X$. Since $\xi\in[-1,1]$, scalar Hoeffding's lemma, applied separately to the eigenvalues of the fixed $H_s$, implies
\[
\mathbb E\exp\!\left(\frac{\theta(\xi-\mathbb E\xi)H_s}{n_X}\right)
\preceq\exp\!\left(\frac{\theta^2H_s^2}{2n_X^2}\right).
\]
The matrix Laplace-transform bound for independent sums~\cite[Theorem 3.6]{Tropp} now gives
\[
\Pr\{\norm{\widehat C_{yz}-C_{yz}}_2\ge r\}
\le4\exp\!\left[-\frac{n_Xr^2}{2\,3^h(4+\sqrt2)}\right].
\]
This uses~\eqref{eq:blockvariance} for both diagonal blocks of $\sum_s H_s^2$. The largest eigenvalue of a Hermitian dilation equals the spectral norm of its off-diagonal block; no additional two-sided factor is needed. Each of six failures is at most $\alpha_X/6$ at~\eqref{eq:blockconfidence}. A union bound completes the proof even though the six estimates share observations.
\end{proof}
Define $R^+_{yy}=0$ and, symmetrically for $y\ne z$,
\begin{equation}\label{eq:Rplus}
R^+_{yz}=\norm{\widehat C_{yz}-aI_2}_2+r_{h(y,z)}.
\end{equation}
The triangle inequality gives $R\le R^+$ on the six-block event. Nonnegative matrix domination implies spectral-norm domination: $|Ax|\le A|x|\le B|x|$ whenever $0\le A\le B$. Applying this also to $M$, Theorem~\ref{thm:main} yields, with probability at least $1-\alpha$,
\begin{equation}\label{eq:confidence}
\norm{G-T_a}_\diamond
\le\min\{2,2\norm{M^+}_2+d^++\norm{R^+}_2\}.
\end{equation}
No projection of $\widehat C$ onto positive matrices is required.
For arbitrary positive per-configuration counts $n_s$ fixed in advance, replace $3^h(4+\sqrt2)/n_X$ by the largest eigenvalue of $\sum_s A_{yz,s}A_{yz,s}^\dagger/n_s$. The right square sum is identical because each $A_{yz,s}$ is a complex scalar times a Hermitian $D_{s_u}$. The same proof applies; the companion implementation validates these fixed schedules.

\subsection{Calibration envelopes}
Calibration errors must be bounded independently. Suppose the actual parity means differ from the ideal ones for the same $G$ by at most $\delta_{s,t}$, and the actual computational probabilities by at most $\gamma_{o,u,y}$. The probability limits~\eqref{eq:cp} cover actual probabilities; replace them by $\min\{1,p^++\gamma_{o,u,y}\}$ to bound the ideal ones. In~\eqref{eq:Rplus}, add the deterministic bias
\begin{equation}\label{eq:spam}
b_{yz}=\sum_s\norm{A_{yz,s}}_2\delta_{s,y\oplus z}.
\end{equation}
Theorem~\ref{thm:blocks} still concentrates around the actual means, while~\eqref{eq:spam} transfers their expectation to the ideal kernel. The final guarantee remains~\eqref{eq:confidence} for ideal $G$. For a uniform parity envelope $\delta$, a closed expression is
\begin{equation}\label{eq:uniformspam}
b_{yz}\le(3+\sqrt3)(2+\sqrt2)^{h(y,z)}\delta.
\end{equation}
Here $\sum_u\norm{D_u}_2=3+\sqrt3$, the diagonal $f$ vectors have absolute sum one, and the off-diagonal ones have absolute sum $2+\sqrt2$. For uniform $\delta$, the additive coherence allowance is $2b_1+b_2\le87.4733\delta$. The factor $87.4733$ bounds amplification of a uniform parity-mean error in the coherence term. It comes from the reconstruction weights and from summing two distance-one and one distance-two allowances in each row. Population calibration contributes separately through $M^+$ and $d^+$. These allowances use independently supplied envelopes and remain even as the sampling radii shrink.

For example, a preparation trace distance $\tfrac12\norm{\widetilde\rho_s-\rho_s}_1\le\epsilon_s$ and readout-observable error $\norm{\widetilde O_t-O_t}_\infty\le\eta_t$ give $\delta_{s,t}\le2\epsilon_s+\eta_t$, by channel contraction and $\norm{O_t}_\infty=1$. A computational effect error $\norm{\widetilde E_o-E_o}_\infty\le\zeta_o$ gives $\gamma_{o,u,y}\le\epsilon_{u,y}+\zeta_o$. Preparations here include the same exterior state assumed in~\eqref{eq:compression}; uncontrolled input--exterior correlations are not absorbed silently into these bounds. If the supplied calibration envelopes hold only with probability $1-\beta$, the joint guarantee is at least $1-\alpha-\beta$, without requiring independence from the certification data. Fixed-channel, fixed-readout and independence assumptions still apply; unmodeled drift and optional stopping are outside this theorem.

\subsection{Sufficient-cost illustration}
At ideal target means and zero wrong-output counts, every off-diagonal entry of $M^+$ is $\sqrt{2p_0}$, where $p_0=1-(\alpha_Z/32)^{1/n_Z}$. Each row of the radius matrix has two distance-one and one distance-two edges. Thus the uncapped ideal-data expression is
\begin{equation}\label{eq:idealcost}
6\sqrt{2p_0}+\min\{1,6p_0\}+2r_1+r_2.
\end{equation}
With $n_X=n_Z=n$ and $\alpha_X=\alpha_Z=\alpha/2$, this gives Table~\ref{tab:cost} and Figure~\ref{fig:confidence}. The earlier momentwise prescription bounds 192 parity means and then applies absolute-sum bounds through the Pauli reconstruction; its code and source remain in the supplement. A comparison at identical observations is a sufficient-cost comparison only. The stated shot totals count certification uses only; obtaining the calibration envelopes can require additional resources. Numerical beta quantiles are ordinary floating point, not outward-rounded interval certificates.
A simple sufficient equal design for an ideal bound below $0.1$ uses $n=617{,}000$ and $\alpha_X=\alpha_Z=0.025$. A classwise design uses $n_X=484{,}000$, $n_Z=1{,}137{,}400$, $\alpha_X=0.04$ and $\alpha_Z=0.01$. Formula~\eqref{eq:idealcost} then gives $0.09997684$ at $40{,}075{,}200$ total uses, about $9.7\%$ below the first design. The allocation is chosen before data and is not claimed globally optimal.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{confidence.pdf}
\caption{Ideal-mean 95\% confidence bounds with equal shots in 72 configurations and zero wrong-output counts. Direct six-block concentration and the earlier momentwise bound use identical population limits. Curves show sufficient-cost formulas, not experimental data or a coverage simulation.}\label{fig:confidence}
\end{figure}

\section{A phase-sensitive ambiguity}\label{app:phase}
At $a=1/4$ let $p=(1,1,-1,-1)^{\mathrm T}$, $b=1/2$ and
\begin{equation}\label{eq:Apm}
A_\pm=(1-a)I_4+a\one\one^{\mathrm T}
\ \pm\ \frac{ib}{2}(p\one^{\mathrm T}-\one p^{\mathrm T}).
\end{equation}
Both matrices have unit diagonal and are positive. Their eigenvalues are $3/4$ twice and $5/4\pm\sqrt5/2$, all positive. With $P_\pm=(I\pm Y)/2$, the kernel
\begin{equation}\label{eq:Ykernel}
C=P_+^{\mathrm T}\otimes A_+
+P_-^{\mathrm T}\otimes A_-
\end{equation}
is positive with diagonal blocks $I_2$, and so defines a physical truth-correct channel. For input $\rho_U\otimes\rho_Y$, its output is
\begin{equation}\label{eq:Yaction}
\Tr(P_+\rho_U)(A_+\circ\rho_Y)
+\Tr(P_-\rho_U)(A_-\circ\rho_Y),
\end{equation}
where $\circ$ is entrywise multiplication. If $\Tr(Y\rho_U)=0$, the two weights are equal and the whole output equals $T_{1/4}(\rho_U\otimes\rho_Y)$. Thus arbitrary retained-pair probes cannot resolve the ambiguity when the discarded input is restricted to real states. A $Y$-eigenstate selects one branch and exposes its phase. This explains the discarded-bit $+Y$ preparation in the product frame; it is stronger than a failure of one particular readout.

\section{An exterior-controlled extension}\label{app:exterior}
The same matrices~\eqref{eq:Apm} define channels
\begin{equation}\label{eq:branches}
G_\pm(\rho)=A_\pm\circ\Tr_U\rho.
\end{equation}
Positive unit-diagonal Schur matrices define CPTP maps~\cite{Coherifying,Dephasing}, and $(G_++G_-)/2=T_{1/4}$. Let an exterior bit be measured in its computational basis and apply $G_+$ or $G_-$ according to its value, discarding the exterior. This gives a CPTP channel on the full input.

With exterior state $I_2/2$, the compressed channel equals the target on all inputs, including reference-entangled ones. With exterior $\ket0\bra0$, choose retained input $(\ket0+\ket2)/\sqrt2$, which is a product of one $X$-eigenstate and one computational state. The output difference from the target has a $2\times2$ off-diagonal block with entries $\pm ib/2$, so its trace norm is $b=1/2$. Any fixed computational state on $U$ completes a product input. This construction proves only the stated failure of exterior identifiability. It imposes no local-generator or dynamical budget constraint.

\section{Conditional spectator control}\label{app:boundary}
A small fixed-exterior error alone need not control unknown spectators. We give an elementary sufficient interface that makes the additional physical information explicit. It is not a new Lieb--Robinson estimate; stronger locality methods are established~\cite{BarthelKliesch}.

Consider a qubit ring with $N\ge4$, output window $B=\{i,i+1\}$ and input window $W=\{i,i+1,i+2\}$, ordered as discarded input $i$ and retained source pair $i+1,i+2$. Let a physical endpoint $\Phi$ be generated by integrable, possibly time-dependent onsite and nearest-neighbor GKLS terms $\mathcal L_X(t)$ on that same register. Every term is individually a valid local generator, so deleting boundary terms leaves a CPTP evolution. Charge the displayed decomposition using the lineage convention
\[
\tau_G=\int_0^T\max_j\sum_{X\ni j}\norm{\mathcal L_X(t)}_{2\to2}\,dt,
\]
where the norm is induced by normalized Hilbert--Schmidt norm. Hamiltonian and dissipative parts on one bond may be charged together through their actual superoperator norm. No additional transport register is allowed.

Let $\partial W$ denote the bonds crossing from $W$ to its complement. Write $\beta_\partial$ for their integrated action, and suppose an independent control specification provides
\begin{equation}\label{eq:boundarybudget}
b_\partial\ge\beta_\partial:=\int_0^T\sum_{e\in\partial W}\norm{\mathcal L_e(t)}_{2\to2}\,dt.
\end{equation}
Let $\Phi_B=\Tr_{B^c}\Phi$, and let $G_\tau(\rho)=\Phi_B(\rho\otimes\tau_{W^c})$ be the channel tested by the 72 configurations, with one fixed exterior state. If the finite certificate bounds $\norm{G_\tau-T_a}_\diamond\le\varepsilon$, then
\begin{equation}\label{eq:boundaryresult}
\norm{\Phi_B-T_a\circ\Tr_{W^c}}_\diamond
\le\min\{2,\varepsilon+8b_\partial\}.
\end{equation}
The left side permits arbitrary correlated states of $W$, its exterior and an arbitrary reference.

To prove this, delete the crossing terms and call the resulting endpoint $\Phi^0$. Its reduced output factors as $G^0\circ\Tr_{W^c}$. Duhamel's identity between two CPTP propagators, together with their diamond-norm contraction, gives
\[
\norm{\Phi-\Phi^0}_\diamond
\le\int_0^T\sum_{e\in\partial W}\norm{\mathcal L_e(t)}_\diamond\,dt
\le4b_\partial.
\]
For a map on $d\times d$ matrices, $\norm{L}_\diamond\le d\norm L_{2\to2}$: stabilize at reference dimension $d$, use $\norm X_1\le d\norm X_{\rm F}$ on the $d^2$-dimensional joint space and $\norm X_{\rm F}\le\norm X_1$. Each crossing edge has $d=4$. Partial trace and insertion of the fixed exterior are contractions, so both $\norm{\Phi_B-G^0\Tr_{W^c}}_\diamond$ and $\norm{G_\tau-G^0}_\diamond$ are at most $4b_\partial$. The triangle inequality proves~\eqref{eq:boundaryresult}.

This interface requires a separately justified small boundary action, not an estimate extracted from the 72 outcomes. The actual action obeys $\beta_\partial\le2\tau_G$. Knowing only $\tau_G\le4$ therefore supplies the valid choice $b_\partial=8$, for which~\eqref{eq:boundaryresult} is vacuous. A supplied upper bound need not itself be at most $2\tau_G$; one may use the smaller of independent valid bounds. A useful bound needs $\varepsilon+8b_\partial<2$. Thus neither a budget-four obstruction nor a budget-four local realization is established. The arbitrary CPTP exterior example in Appendix~\ref{app:exterior} remains only an identifiability warning. No inverse-noise map or stopped global proof is used.

\section{Companion artifact identification}\label{app:artifacts}
The \emph{C129-R09 companion reproducibility supplement}, dated 9 November 2026~\cite{C129Artifacts}, is retained in the private research archive. Its entry point is \path{supplement/README.md}, and its manifest binds each archived file by SHA-256. The supplement distinguishes:
\begin{itemize}\setlength{\itemsep}{1pt}
\item \path{predecessor_R06/source_DRE8/}: the unchanged analytic source report and verifier;
\item \path{predecessor_R06/formal_inherited_16/}: selected original sources and accepted compiler evidence for the earlier finite development;
\item \path{predecessor_R06/formal_decoded_15/}: the exact later decoded-kernel/acquisition sources, compilation logs, axiom audit and claim map;
\item \path{predecessor_R06/analytic_additions/}: separate proofs and tests for the rotation equality, sufficient edge radius and positive-transposition example.
\end{itemize}
The analytic source is the DRE8 stage of the supplied D50D-UL005-08 cumulative archive. The inherited formal packet is \path{C129-LEAN1-DRE7_COMPLETED_ILVE_20261026.zip}; its complete archive hash and selected-file bindings appear in the source index. The newer decoded packet is identified by its fifteen-module manifest and validation record. The current extension has its own two-module manifest and preserves the older records as historical evidence. These identifiers distinguish the two formal scopes without equating either with the main norm theorem.

The source audit reports 90 channels, 270 complex-observable/reference probes and 624 ring checks; an additional finite audit uses 48 channels, target endpoints, nonunital examples, Kraus-gauge changes and references through dimension eight. The revision adds independent regression controls for the three analytic additions. None is an experiment or a proof by numerical sampling. The companion is cited by its private archival version and date.

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}